\documentclass[11pt,a4paper,twoside,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.098,0.255,0.400}
\usepackage[unicode,colorlinks=true,allcolors=linkblue,
  pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksnumbered=true,
  pdftitle={Failure of upper semicontinuity for Rouquier and diagonal dimensions},
  pdfauthor={Xianyu Hu and Maximilian Schimpf},
  pdfsubject={An algebraic construction and a geometric realization by projective bundles},
  pdfkeywords={Rouquier dimension, diagonal dimension, semiorthogonal decompositions, families}]{hyperref}

\theoremstyle{definition}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cX}{\mathcal X}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\Db}{\mathrm D^{\mathrm b}}
\newcommand{\R}{\mathbf R}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Lotimes}{\mathbin{\otimes^{\mathbf L}}}
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\Rdim}{Rdim}
\DeclareMathOperator{\Ddim}{Ddim}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\id}{id}
\newcommand{\RHom}{\R\!\operatorname{Hom}}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\title[Failure of upper semicontinuity for Rouquier and diagonal dimensions]
  {Failure of upper semicontinuity for\\
   Rouquier and diagonal dimensions}

\author{Xianyu Hu}
\address[Xianyu Hu]{Fakult\"at f\"ur Mathematik,
  Technische Universit\"at M\"unchen, M\"unchen, Germany}
\email{\href{mailto:xianyu.hu@tum.de}{xianyu.hu@tum.de}}

\author{Maximilian Schimpf}
\address[Maximilian Schimpf]{Shanghai Center for Mathematical Sciences, Fudan University, Shanghai, China}
\email{\href{mailto:maxschimpf@fudan.edu.cn}{maxschimpf@fudan.edu.cn}}

\thanks{Draft for discussion, 12 December 2026.}

\begin{document}

\begin{abstract}
For each $n\geq 2$ we construct a smooth proper family of ordinary algebras
over the affine line in which both the Rouquier dimension and the diagonal
dimension drop from $n$ to $1$ at the origin. We rescale multiplication on
the radical of the Beilinson algebra of $\PP^n$. The resulting family admits
a geometric realization as the right orthogonal to a relative exceptional
collection of line bundles. For a drop from $2$ to $1$ we also give a direct
construction on threefolds, using a rank-two bundle on $\PP^1\times\PP^1$.
\end{abstract}

\maketitle

\section*{Introduction}
The Rouquier dimension of a triangulated category measures how many cones
one needs to build all objects from a single generator. The diagonal dimension
asks for a construction of the identity kernel from an exterior product.
Elagin and Lunts expected both invariants to be upper semicontinuous in
smooth proper families of dg algebras \cite[\S\S 3.4 and 4.6]{EL}.
In particular, specialization should never decrease either dimension.

We work over a field $k$. Write $R=k[t]$, $T=\Spec R$, and
$A_x=A\Lotimes_R\kappa(x)$ for the fibre at $x\in T$. We abbreviate the
dimensions of $\Perf(A_x)$ to $\Rdim(A_x)$ and $\Ddim(A_x)$.
\begin{mainthm}\label{thm:main}
For every $n\geq 2$ there is a finite free $R$-algebra $A$,
perfect as a module over $A^{\op}\otimes_R A$, such that
\[
  \Rdim(A_x)=\Ddim(A_x)=
  \begin{cases}
     n & \text{if }x\ne 0,\\
     1 & \text{if }x=0.
  \end{cases}
\]
For $x\ne 0$ we have $\Perf(A_x)\simeq\Db(\PP^n_{\kappa(x)})$.
The special fibre has square-zero radical.
\end{mainthm}
\noindent
The locus where either dimension is at most one is the singleton $\{0\}$.
Thus both expectations fail, with no bound on the size of the drop.

\begin{mainthm}\label{thm:geom}
For $A$ as in Theorem~\ref{thm:main}, there exists a smooth projective family
$\cX\to T$ with a relative exceptional collection of line bundles
$F_1,\ldots,F_s$ such that
\[
   \gen{F_{1,x},\ldots,F_{s,x}}^\perp
       \simeq \Perf(A_x)\qquad\text{for every }x\in T.
\]
There is also a family of threefolds with $s=5$ for which both
dimensions of the right orthogonal drop from $2$ to $1$.
\end{mainthm}
\noindent
Here $F_{i,x}$ denotes restriction to the fibre, and $\cT^\perp\subset\Db(\cX_x)$ consists of
objects $G$ satisfying $\RHom(E,G)=0$ for all $E\in\cT$. The dimensions
in Theorem~\ref{thm:geom} concern admissible components. The question for
the entire derived category is separate. We impose no condition that
the $F_i$ be powers of a single polarization.

\subsection*{Relation to earlier work}
Elagin's example \cite[Introduction, item~(4)]{E} has three vertices,
with arrows $x,y$ between successive vertices and $z$ from the first to
the last. The relation $yx=tz$ gives a jump in Rouquier dimension from
$0$ to $1$. We use the same scaling with a different starting algebra.
The radical-square-zero degeneration itself is familiar, as discussed
for instance in \cite[\S 4]{WAK}. The choice of the general fibre
determines how far the dimensions~can~fall.

We first prove the algebraic statement and realize its smallest case
by blowing up a moving plane. We then adapt Orlov's projective bundle
construction to the entire family. The final section gives the threefold
example and proves its lower bound using Koszul complexes.
\section{Directed algebras and generation}\label{sec:bar}
For a triangulated category $\cT$, let $\gen{G}_0$ consist of direct summands
of finite sums of shifts of $G$. Inductively, $\gen{G}_{d+1}$ is the closure
under these operations of extensions of objects of $\gen{G}_d$ by objects
of $\gen{G}_0$. Then $\Rdim(\cT)$ is the least $d$ with $\cT=\gen{G}_d$
for some $G$, or infinity if no such $d$ exists.

For an algebra $B$ over a field $K$, write $\Perf(B)$ for its category of perfect right modules.
If $B$ is smooth and proper, its diagonal dimension is the least $d$ such that
\[
  B\in\gen{U\otimes_K V}_d\ \subset\ \Perf(B^{\op}\otimes_K B)
\]
for some $U\in\Perf(B^{\op})$ and $V\in\Perf(B)$. Both dimensions are
invariant under derived Morita equivalence. In particular we use the induced
enhancement on admissible subcategories. The inequality
$\Rdim(B)\leq\Ddim(B)$ follows by applying $N\Lotimes_B-$ to a construction
of the diagonal. Indeed, $(N\Lotimes_B U)\otimes_K V$ lies in
$\gen{V}_0$ for every perfect $N$ \cite[Prop.~4.10]{EL}.

\subsection{A finite resolution}
Let $\Lambda$ be $R$ or a field. We call a unital $\Lambda$-algebra $C$
\emph{split directed} if it has orthogonal idempotents $e_0,\ldots,e_m$
summing to $1$, with
\[
 e_iCe_i=\Lambda e_i\simeq\Lambda,\qquad e_jCe_i=0\ \text{for }j<i,
 \qquad e_jCe_i\ \text{finite free over }\Lambda.
\]
Write $S=\bigoplus_i\Lambda e_i$ and $I=\bigoplus_{j>i}e_jCe_i$.
The projection $C=S\oplus I\to S$ is an algebra map.

\begin{lemma}\label{lem:bar}
A split directed algebra $C$ is perfect over $\Lambda$ and over
$C^{\op}\otimes_\Lambda C$. Every fibre $B$ over a field has global
dimension at most $m$ and $\Rdim(B)\leq\Ddim(B)\leq m$.
\end{lemma}
\begin{proof}
Use the normalized bar resolution relative to $S$. Its term in homological
degree $q\geq 0$ is
\begin{equation}\label{eq:bar}
 C\otimes_S I^{\otimes_S q}\otimes_S C,\qquad I^{\otimes_S 0}=S .
\end{equation}
The differential is the alternating sum of adjacent multiplications, with
augmentation given by multiplication. The usual contraction inserts $1$
on the left and projects the previous first factor to $I$. In degree $-1$
it sends $c$ to $1\otimes c$. Thus the augmented resolution is split over
the right copy of $C$.

A nonzero tensor in the middle of \eqref{eq:bar} requires a strictly
increasing chain of $q+1$ vertices, so $q\leq m$. Each term is a finite
sum of $Ce_j\otimes_\Lambda e_iC$, which are projective bimodules.
The same resolution works after any field base change. Tensoring it with
a module gives a projective resolution of length at most $m$. On the
diagonal itself the terms are summands of sums of $B\otimes_K B$, giving
the asserted bound over the residue field $K$.
\end{proof}

\subsection{The square-zero fibre}
We record the exact value needed below. The upper bound is the
two-step radical filtration of the diagonal \cite[Prop.~3.11]{E}.
\begin{lemma}\label{lem:square}
Let $B$ be split directed over a field $K$, with radical $J$ satisfying
$J^2=0$. If $\dim_K e_jJe_i\geq 2$ for some $i<j$, then
$\Rdim(B)=\Ddim(B)=1$.
\end{lemma}
\begin{proof}
Both outer terms of the exact sequence of bimodules
\[
 0\longrightarrow J\longrightarrow B\longrightarrow B/J\longrightarrow 0
\]
are annihilated on both sides by $J$. Since $B/J$ is a product of copies
of $K$, they are sums of exterior products of simple left and right modules.
These simples are perfect by Lemma~\ref{lem:bar}. Taking the sums of all
left and all right simples as the two factors gives $\Ddim(B)\leq 1$.

For the other inequality, keep only the two vertices and two independent
arrows between them. The resulting Kronecker algebra is a quotient because
all radical products vanish. For $r\geq 1$ take the representation with
$K^r$ at both ends and maps $1$ and a single nilpotent Jordan block of
size $r$. Its endomorphism algebra is $K[u]/(u^r)$, which is local.
Inflation therefore gives infinitely many indecomposable $B$-modules,
pairwise nonisomorphic even up to shift. All are perfect. In a
Krull--Schmidt category generated in zero cones every indecomposable
is a shift of a summand of the generator, a contradiction.
\end{proof}

\section{A degeneration of the Beilinson algebra}\label{sec:deg}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $W=H^0(\PP_k^n,\OO(1))$ and set
\[
 B=\End_{\PP^n_k}\!\left(\bigoplus_{i=0}^n\OO(i)\right),
 \qquad e_jBe_i=\Sym^{j-i}W\quad(j\geq i).
\]
Here $e_i$ projects onto $\OO(i)$, and multiplication is composition.
Write $B=S\oplus J$ with $S=\bigoplus_i ke_i$ and $J=\rad B$.
On $A=(S\oplus J)\otimes_k R$ retain the products involving $S$ and put
\begin{equation}\label{eq:prod}
  u\star v=t\,uv\qquad(u,v\in J).
\end{equation}
Equivalently $A$ is the subalgebra $S[t]\oplus tJ[t]$ of $B[t]$, by the
map $s+u\mapsto s+tu$. This proves associativity. The algebra is finite
free and split directed, so Lemma~\ref{lem:bar} gives relative smoothness.
The inclusion becomes an isomorphism after inverting $t$.

For $x\ne0$, Beilinson's full strong exceptional collection \cite{B}
identifies $\Perf(A_x)$ with $\Db(\PP^n_{\kappa(x)})$. Rouquier's
geometric lower bound \cite[Prop.~7.16]{R} and Lemma~\ref{lem:bar} give
\[
 n\leq \Rdim(A_x)\leq\Ddim(A_x)\leq n .
\]
At the origin the radical is still $J$ as a vector space, represented
in the subalgebra model by $tJ[t]/t^2J[t]$. Its product is zero and
$e_1Je_0=W$ has dimension $n+1$. Lemma~\ref{lem:square} finishes the proof.
\end{proof}

\begin{remark}\label{rem:example}
For $n=2$ the three forward spaces are $W,W,\Sym^2 W$, of dimensions
$3,3,6$. Only the composition $W\otimes W\to\Sym^2 W$ changes. In
particular, the six maps from the first vertex to the third survive at
the origin even though all length-two compositions vanish.
\end{remark}

\subsection{Blowing up a moving plane}
There is a direct geometric realization of the family in
Remark~\ref{rem:example}. On $Z=\PP^2_k$ with coordinates $z_0,z_1,z_2$
take
\[
 p:Y=\PP_Z\bigl(\OO(2)\oplus\OO^{\oplus3}\bigr)\longrightarrow Z,
 \qquad L=\OO_p(1)\otimes p^*\OO(-1).
\]
We use the convention that projective bundles parametrize line quotients.
The surjection
\[
 \OO(2)\oplus\OO^{\oplus3}
    \xrightarrow{\ (t,\,z_0^2,\,z_1^2,\,z_2^2)\ }\OO(2)
\]
on $Z_T=Z\times T$ defines a section $s:Z_T\to Y_T$. Indeed, the three
squares have no common zero. We have $s^*L=\OO(1)$ and
$p_*L=\OO(1)\oplus\OO(-1)^{\oplus3}$. Thus the restriction of sections
is $t\,\id$ on $W\otimes_k R$. At zero the plane lies in the base locus
of $L$.

Blow up the image of $s$ and write $f:X\to Y_T$ for the blowup,
$i:D\hookrightarrow X$ for the exceptional divisor and $r:D\to Z_T$
for its projection. The centre is smooth of codimension three,
so $X\to T$ is a smooth projective family of fivefolds. The triple
\[
        \OO_X,\qquad f^*L,\qquad i_*r^*\OO(2)
\]
is relative exceptional by Orlov's projective bundle and blowup formulas
\cite{PB}. Indeed $\R p_*L^{-1}=0$, and the untwisted exceptional-divisor
block can be placed immediately after $f^*\Perf(Y_T)$
\cite[Thms.~1.4 and 1.6]{K}. For $G=\OO_{Y_T},L$, adjunction gives
\[
  \RHom_X(f^*G,i_*r^*\OO(2))
    \simeq \RHom_{Z_T}(s^*G,\OO(2)).
\]
Hence the forward spaces, in the order $(0,1),(1,2),(0,2)$, are
$W,W,\Sym^2 W$ tensored with $R$, all concentrated in degree zero.
Composition restricts a section of $L$ to the centre and then multiplies
by a linear form. It is exactly $t\mu$, where $\mu$ is symmetric
multiplication. Thus the triple realizes the algebra family for $n=2$.
We next obtain a line-bundle complement for arbitrary $n$.

\section{Relative geometric realization}\label{sec:real}
We give a relative form of Orlov's construction by successive projective
bundles \cite[Prop.~2.5 and Thm.~2.6]{O}. We keep track of the
complementary line bundles and of compatibility with restriction
to each fibre.

Write $\PP_Z(F)$ for the space of one-dimensional quotients of $F$, so
$\pi_*\OO_\pi(1)=F$. On a smooth projective $f:X\to T$ write
$\RHom_X(U,V)$ for $\R f_*(U^\vee\Lotimes V)$, regarded as an $R$-complex
since $T$ is affine. An ordered collection $(L_0,\dots,L_a)$ is
\emph{relative exceptional} if $\RHom_X(L_i,L_i)=R$ via the unit and
$\RHom_X(L_j,L_i)=0$ for $j>i$. It is full if it generates $\Perf(X)$
over $\Perf(T)$. We check fullness over $T$ and on its fibres.

\begin{proposition}\label{prop:real}
Let $C$ be split directed over $R$ with vertices $0,\ldots,m$. There
is a tower $X\to T$ of projective bundles and a fully faithful
$R$-linear functor
\[
   \Phi:\Perf(C)\longrightarrow\Perf(X)
\]
taking $e_iC$ to vector bundles $E_i$. The rank-one vertex modules
$S_m,\ldots,S_0$ go to the initial terms of a full relative exceptional
collection of line bundles. These assertions hold after restriction to
any fibre.
\end{proposition}
\begin{proof}
Here $S_i$ is $R$ supported at vertex $i$ with the strictly off-diagonal
ideal acting by zero. Every right $C$-module $N$ finite free over $R$ has a
filtration
\[
 N_{\leq i}=\bigoplus_{j\leq i}Ne_j,\qquad
 N_{\leq i}/N_{\leq i-1}\simeq Ne_i\otimes_R S_i .
\]
Directedness makes these submodules, and $Ne_i$ is free since $R=k[t]$
is a principal ideal domain. Such modules are perfect by tensoring the
bar resolution \eqref{eq:bar} on the left with $N$. In particular the
$S_i$ generate $\Perf(C)$, since their thick closure contains $C$.

\step{Adding a vertex}
For $m=0$ take $X=T$ and $E_0=\OO_T$. Assume the assertion for
$B=eCe$ with $e=e_0+\cdots+e_{m-1}$, and write $X$ for the tower
already constructed, with functor $\Phi_B$. The extension to $C$ is
specified by the right $B$-module
\[
 M=e_mCe,\qquad C=\begin{pmatrix} B&0\\ M&R\end{pmatrix}.
\]
The object $U=\Phi_B(M)$ is a vector bundle. Indeed, the preceding
filtration expresses it as successive extensions of sums of the line
bundles $\Phi_B(S_i)$.

Pass to $Z=X\times_k\PP^1$ and suppress all pullbacks from $X$.
Pullback is fully faithful by the projective bundle formula \cite{PB}.
For a relatively ample line bundle $H$ on $X$ and $a\gg0$ set
$D=H^{\otimes a}\boxtimes\OO_{\PP^1}(1)$. Then $D\otimes U^\vee$
is globally generated, since $T$ is affine. Moreover
\begin{equation}\label{eq:orth}
   \RHom_Z(D,V)=0
   \quad\text{for every }V\text{ pulled back from }X
\end{equation}
by the acyclicity of $\OO_{\PP^1}(-1)$. Choose a surjection with kernel
$F$, increasing $b$ if necessary to ensure $\operatorname{rk}F\geq2$,
\begin{equation}\label{eq:F}
  0\longrightarrow F\longrightarrow (D^{-1})^{\oplus b}
      \longrightarrow U^\vee\longrightarrow 0 .
\end{equation}

\step{The new vector bundle}
Let $\pi:Y=\PP_Z(F)\to Z$ and $\xi=\OO_\pi(1)$. Pull back
\eqref{eq:F} and push out along the universal quotient $\pi^*F\to\xi$.
The middle term of the resulting extension is denoted by $E_m^\vee$.
Dualizing gives
\begin{equation}\label{eq:new}
 0\longrightarrow\pi^*U\xrightarrow{j} E_m
       \longrightarrow \xi^{-1}\longrightarrow0 .
\end{equation}
Since $\R\pi_*\xi^{-1}=0$, the map $j$ induces $U\simeq\R\pi_*E_m$.
Pushing the universal quotient forward gives the identity of $F$.
The pushout diagram therefore gives
\[
 \R\pi_*E_m^\vee\simeq (D^{-1})^{\oplus b}.
\]
For every $V$ pulled back from $X$, the projection formula and
\eqref{eq:orth} now imply
\[
 \RHom_Y(\pi^*V,E_m)\simeq\RHom_Z(V,U),
 \qquad
 \RHom_Y(E_m,\pi^*V)=0 .
\]
In particular $\RHom_Y(E_m,\pi^*U)=0$. Also
$\RHom_Y(\pi^*U,\xi^{-1})=0$. Applying these vanishings to
\eqref{eq:new} identifies
$\RHom_Y(E_m,E_m)\simeq\RHom_Y(E_m,\xi^{-1})\simeq R$.

\step{The endomorphism algebra}
Put $E'=\bigoplus_{i<m}\pi^*E_i$. By induction the complex
$\RHom_Y(E',E_m)$ identifies with $\RHom_B(B,M)=M$ as a right
$B$-module, with action given by precomposition. The reverse complex
vanishes. Thus $E'\oplus E_m$ has no higher self-extensions and its
endomorphism algebra is $C$. Sending the projectives to the indicated
bundles gives the desired fully faithful functor. Indeed, the induced
functor on bounded complexes of projectives is fully faithful on the
generators and all their shifts, hence on their thick closure.

It remains to identify the new vertex line. Regard a right $B$-module
as a $C$-module with zero component at the last vertex. This operation
takes $e_iB$ to $e_iC$ for $i<m$, so the functor on the old subcategory
is the pullback of $\Phi_B$. In particular $M$ goes to $\pi^*U$.
Consider the sequence
\[
    0\longrightarrow M\xrightarrow{\iota} e_mC\longrightarrow S_m
      \longrightarrow0 .
\]
The map $j$ of \eqref{eq:new} induces an isomorphism on $\RHom_Y(V,-)$
for every $V$ in the old subcategory, since $\xi^{-1}$ is right
orthogonal to it. Hence $\Phi(\iota)$ factors uniquely as $j$ composed
with an endomorphism of $\pi^*U$. Under $\Hom_Y(E',-)$ this endomorphism
is the identity of $M$ by our identification of the off-diagonal
module. Full faithfulness on the old subcategory shows that it is the
identity of $\pi^*U$. Taking cones gives $\Phi(S_m)=\xi^{-1}$.

\step{Completing the line bundles}
Use the two blocks of degrees $0,1$ on $Z$ so that the old vertex
lines still come first. On $Y$ take projective bundle blocks of degrees
$-1,0,\ldots,\operatorname{rk}F-2$. In degree $-1$ use a full line
collection on $Z$ ending in $\OO_Z$, obtained by tensoring any such
collection by the inverse of its last term. In degree zero use the
collection beginning with the old vertex lines. Thus $\xi^{-1}$ is
immediately followed by the old lines.

Write the resulting collection as $(\mathcal P,\xi^{-1},\mathcal L,\mathcal Q)$
where $\mathcal L$ is the list of old vertex lines in reverse vertex
order. Move the initial terms to the end by inverse relative Serre
duality, ignoring shifts. This gives
\[
  (\xi^{-1},\mathcal L,\mathcal Q,\mathcal P\otimes\omega_{Y/T}^{-1}).
\]
On each fibre this is the usual rotation of a full exceptional collection,
so each backward morphism complex vanishes by base change.

To check fullness over $T$, observe that a relative exceptional
line bundle $L$ defines an admissible copy of $\Perf(T)$ via tensoring
with $L$. Its right adjoint is $\RHom_Y(L,-)$, and relative duality
gives the left adjoint. A perfect complex right orthogonal to all the
rotated terms restricts by base change to an object right orthogonal
to a full collection on each fibre. It is therefore zero.

\step{Base change}
The construction uses locally split short exact sequences of vector
bundles. The old projectives and the module $M$ are free over $R$, and
the bar resolution computes their derived restrictions by ordinary base
change. In particular the extension \eqref{eq:new} remains exact.
Proper base change for perfect complexes identifies the endomorphism
algebra of the restricted bundles with $C\otimes_R\kappa(x)$ in degree
zero. The same computation thus identifies the projectives and vertex
modules on every fibre.
\end{proof}

\begin{proof}[Proof of the first assertion of Theorem~\ref{thm:geom}]
Apply Proposition~\ref{prop:real} to $A$ of Theorem~\ref{thm:main}. The
initial vertex lines generate the image of $\Perf(A)$, and the remaining
line bundles form the required collection. Writing $L_i=\Phi(S_i)$, we obtain
\[
 \Perf(X)=\gen{L_n,\ldots,L_0,F_1,\ldots,F_s},\qquad
 \gen{F_1,\ldots,F_s}^{\perp}=\gen{L_n,\ldots,L_0}\simeq\Perf(A).
\]
This decomposition restricts to each fibre, as required.
\end{proof}

\pagebreak
\section{An explicit family of threefolds}\label{sec:three}
For the second assertion of Theorem~\ref{thm:geom} we use a single
$\PP^1$-bundle over a quadric surface. The forward spaces now have
dimensions $6,4,12$, so we will prove the lower bound directly.

\subsection{The bundle}
On $Q=\PP^1_x\times\PP^1_y$ put $H=\OO(2,1)$, $L=\OO(3,2)$.
Let $M$ be the kernel of the composite
\begin{equation}\label{eq:maps}
 \OO(1,-1)^{\oplus3}
 \xrightarrow{\ \left(\begin{smallmatrix}
 y_0^3&y_1^3&0\\0&y_0^3&y_1^3
 \end{smallmatrix}\right)\ }
 \OO(1,2)^{\oplus2}
 \xrightarrow{\ (x_0^2,\,x_1^2)\ } L .
\end{equation}
Both maps are everywhere surjective. Computing their kernels by
determinants gives an extension
\begin{equation}\label{eq:ext}
 0\longrightarrow P\longrightarrow M\longrightarrow N\longrightarrow0,
 \qquad P=\OO(1,-7),\quad N=\OO(-1,2).
\end{equation}
On $Q_T=Q\times T$ push out \eqref{eq:ext} by $t:P\to P$, and denote
the middle bundle by $\cM$. Thus $\cM_1=M$ and $\cM_0=P\oplus N$.
Set
\[
  \pi:\cX=\PP_{Q_T}(\cM)\longrightarrow Q_T,\qquad
  \xi=\OO_\pi(1).
\]
This is a smooth projective family of threefolds over $T$. Omitting
pullbacks, set
\[
  \cA_z=\gen{\OO_{\cX_z},H,\xi[1]}\ \subset\ \Db(\cX_z)
   \qquad(z\in T).
\]

\subsection{The five complementary lines}
On $Q$ the collection
$(\OO(-1,0),\OO,H,\OO(3,1))$ is full exceptional by the projective
bundle formula for the first projection. Moving its last term to the
front by Serre duality gives
$(\OO(1,-1),\OO(-1,0),\OO,H)$ up to shift. Use this in the first
block on $\cX$ and use $\xi$ times the collection
$(\OO,\OO(1,0),\OO(0,1),\OO(1,1))$ in the second.
Since $\det\cM=\OO(0,-5)$, the anticanonical bundle relative to $T$
is $\xi^2(2,7)$, where $\xi^a(b,c)=\xi^{\otimes a}\otimes\OO(b,c)$.
Rotating the first two terms to the end yields a full relative
collection beginning with $\OO,H,\xi$. The five remaining line bundles are
\begin{equation}\label{eq:tail}
   \xi(1,0),\quad \xi(0,1),\quad \xi(1,1),\quad
   \xi^2(3,6),\quad \xi^2(1,7).
\end{equation}
Their right orthogonal on each fibre is $\cA_z$.

\subsection{The composition map}
Write $q:Q_T\to T$ for the projection and $V(-H)=V\otimes H^{-1}$.
By the K\"unneth formula, $N$ and $P(-H)$ are acyclic. The only
cohomology of $P$ and $N(-H)$ is in degree one, of dimensions $12$
and $4$, respectively. Thus projection to $N$ and inclusion of $P$
identify
\begin{align*}
 R^1q_*\cM(-H)&\simeq H^1(Q,N(-H))\otimes_k R,\\
 R^1q_*\cM&\simeq H^1(Q,P)\otimes_k R .
\end{align*}
All other direct images vanish. The pushout map $M\otimes_k R\to\cM$
induces the identity in the first of these frames and multiplication by
$t$ in the second. Naturality of multiplication by a section of $H$
therefore identifies the relative composition with $t$ times the
composition at $1$.

To compute the latter, use the kernel sequence
$0\to M\to\OO(1,-1)^{\oplus3}\to L\to0$.
Its middle term is acyclic both before and after twisting by $H^{-1}$.
The two boundary maps identify $H^1(Q,M(-H))$ with $H^0(Q,L(-H))$
and $H^1(Q,M)$ with $H^0(Q,L)$, compatibly with multiplication.
Since $\R\pi_*\xi=\cM$, the shift in $\xi[1]$ puts the forward
morphisms in degree zero. The triple is strong and its only nontrivial
composition between distinct vertices is
\begin{equation}\label{eq:mult}
 H^0(\OO(2,1))\otimes H^0(\OO(1,1))
       \xrightarrow{\ t\mu\ } H^0(\OO(3,2)),
\end{equation}
extended to $R$, with $\mu$ ordinary multiplication of sections.
Thus $\cA_z$ is the perfect category of the triple's endomorphism
algebra. Lemma~\ref{lem:square} gives
$\Rdim(\cA_0)=\Ddim(\cA_0)=1$.

\pagebreak
\subsection{A lower bound from an affine chart}
Fix $z\ne0$ and put $K=\kappa(z)$. Rescaling the last space in
\eqref{eq:mult} identifies the product with $\mu$. Denote the resulting
algebra by $C$ and its right projectives by $P_i=e_iC$, for $0\leq i\leq2$.
We have $\Hom_C(P_i,P_j)=e_jCe_i$.

On the standard chart $U=\AAf^2_K\subset Q_K$, write $x=x_1/x_0$,
$y=y_1/y_0$. Trivialize $\OO,H,L$ using the coordinates $x_0,y_0$.
Send the three projectives to $\OO_U$ and all forward maps to
multiplication by the corresponding polynomials. This respects composition
by \eqref{eq:mult}. Extending to finite sums and summands and then to
bounded complexes gives an exact functor
\[
     \Psi:\Perf(C)\longrightarrow\Perf(U).
\]
Each of the two consecutive arrow spaces contains the polynomials
$1,x,y$ after restriction. For every $(a,b)\in K^2$ we therefore have a
complex in $\Perf(C)$
\begin{equation}\label{eq:koszul}
 P_0 \xrightarrow{\ \binom{x-a}{y-b}\ } P_1^{\oplus2}
 \xrightarrow{\ (-(y-b),\,x-a)\ } P_2 .
\end{equation}
The composite is zero since it restricts to zero on the dense chart.
The complex maps under $\Psi$ to the Koszul resolution of the
skyscraper sheaf at $(a,b)$, with the last term placed in degree~zero.

For a closed point $p$ with $K'=\kappa(p)\ne K$, use restriction of scalars. Form \eqref{eq:koszul} over
$K'$ with $a,b$ the coordinate values at $p$ and restrict scalars to
$C$. The terms remain projective since $K'/K$ is finite. Under $\Psi$
this replaces each coefficient in $K'$ by its multiplication matrix over
$K$, so the image is the finite pushforward of the Koszul resolution
along $U_{K'}\to U$. It resolves $\kappa(p)$.

Suppose $\Perf(C)=\gen{G}_1$. Choose a closed point $p$ in a nonempty
open subset of $U$ where the finitely many cohomology sheaves of
$\Psi(G)$ are locally free. At the local ring $D=\OO_{U,p}$ the complex $\Psi(G)_p$ splits into
shifts of finite free modules, since its cohomology is free. The assumed
generation in one cone would give $\kappa(p)\in\gen{D}_1$.
This contradicts Rouquier's local lower bound \cite[Prop.~7.14]{R}
because $\dim D=2$. Thus Lemma~\ref{lem:bar} gives
\[
   2\leq\Rdim(\cA_z)\leq\Ddim(\cA_z)\leq2.
\]
This proves the remaining assertion of Theorem~\ref{thm:geom}. \hfill$\square$

\end{document}